\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Noninjectivity of the Dimension Completion of the Grothendieck Ring of Varieties},pdfauthor={Sayed Barez},
 pdfsubject={The dimension filtration in motivic integration},
 pdfkeywords={Grothendieck ring of varieties, dimension completion, Chow motives, Witt groups}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lemma}[prop]{Lemma}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}

\newcommand{\LL}{\mathbb L}
\newcommand{\MH}{\widehat M}
\newcommand{\OO}{\mathcal O}

\newcommand{\qform}[1]{\langle #1\rangle}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Bl}{Bl}

\allowdisplaybreaks[1]
\title{\LARGE Noninjectivity of the Dimension Completion\\[3pt]of the Grothendieck Ring of
Varieties}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We answer Denef and Loeser's injectivity question negatively over every field of characteristic zero. We construct two smooth projective rational threefolds over $\mathbb Q$ of Picard number seven with isomorphic integral Chow motives. After every field extension their classes agree in the dimension completion and in the Grothendieck ring of stacks with affine stabilizers, yet remain distinct modulo $(4,\mathbb L+1)$ after inverting the affine line $\mathbb L$. The construction uses two integral permutation lattices and the quotient curves of a dihedral cover of an elliptic curve. A Witt class of the cup product on a Hodge multiplicity space separates the classes. We compute the required multiplicity by good reduction at $5$. Over a field $k$ of characteristic zero the kernel of completion has cardinality $|k|$, even after reduction modulo four.
\end{abstract}

\section{Introduction}

Let $k$ be a field of characteristic zero. Write $R_k=K_0(\Var_k)$ for the Grothendieck ring
of varieties with integral coefficients, $\LL=[\A^1_k]$ and $M_k=R_k[\LL^{-1}]$. The dimension
filtration is the decreasing filtration by subgroups
\[
 F^a M_k=\big\langle [X]\LL^{-b}\mid b\ge0,\ b-\dim X\ge a\big\rangle_{\Z}.
\]
Here $[X]$ is the class of a variety modulo the relations $[X]=[Z]+[X\setminus Z]$ for
closed subvarieties $Z\subset X$. The completion $\MH_k=\varprojlim_a M_k/F^a M_k$
is the target of the motivic measure on arc
spaces. Denef and Loeser \cite[p.~15]{DL} ask whether the natural map $M_k\to\MH_k$ is injective.

\begin{theorem}\label{thm:main}
There exist smooth projective rational threefolds $Y_+,Y_-$ over $\Q$, each of geometric
Picard number seven, with isomorphic integral Chow motives. For every field $k$ of
characteristic zero put $\delta_k=[Y_{+,k}]-[Y_{-,k}]$. Then
\begin{equation}\label{eq:main}
          \delta_k\ne0\ \text{in }M_k/(4,\LL+1),\qquad
          \delta_k=0\ \text{in }\MH_k .
\end{equation}
In fact $\delta_k$ vanishes already in the Grothendieck ring of algebraic stacks with affine
stabilizers.
\end{theorem}

Thus a single pair over $\Q$ answers the question over every characteristic-zero field,
including $\C$. For every $b\ge0$ the classes $\LL^b[Y_{+,k}]$ and $\LL^b[Y_{-,k}]$ are
distinct in $R_k$. Yet their difference after localization admits representatives of
arbitrarily negative virtual dimension.

\subsection{The two maps}
Put $S_k=M_k[(\LL^j-1)^{-1}:j\ge1]$. Ekedahl's localization theorem \cite[Theorem~1.2]{Ek}
identifies $S_k$ with the ring of stacks in Theorem~\ref{thm:main}. Each $\LL^j-1$ has inverse
$\sum_{r\ge1}\LL^{-jr}$ in the completion. We have maps
\begin{equation}\label{eq:maps}
                 M_k \xrightarrow{\ \lambda\ } S_k
                      \xrightarrow{\ \theta\ } \MH_k .
\end{equation}
Our examples belong to $\ker\lambda$. The question of injectivity of $\theta$ is separate.

\begin{theorem}\label{thm:size}
For every $k$ as above the kernels of $\lambda$ and $\theta\lambda$ have cardinality $|k|$.
Both kernels still have cardinality $|k|$ for the maps obtained by reducing source and target
modulo four. Moreover, $\LL-1$ is a zero divisor in $R_k$ and $M_k$. Its annihilator in each
ring has cardinality $|k|$, also after reduction modulo four.
\end{theorem}

\subsection{Construction and method}

Start from the elliptic curve and two polynomials
\begin{equation}\label{eq:one}
 E:\ z^2=x^3+x+1,\qquad Y^3+Y+z+1,\qquad W^2-x .
\end{equation}
Let $C$ be the smooth projective splitting cover over $E$. Its deck group is the dihedral
group $D\simeq S_3\times C_2$ of order twelve. Two $D$-sets of Webster \cite[(13)--(14)]{Web}
specify two disjoint unions $C_+$ and $C_-$ of six quotient curves each. Blow up copies of
$\PP^3$ along the two unions. The blowup formula gives
\[
            \delta_\Q=\LL x(C),\qquad x(C)=[C_+]-[C_-].
\]
An integral isomorphism of the permutation lattices gives inverse Chow correspondences between
the unions. Passing to tori constructed from the same lattices gives a polynomial relation in
$R_\Q$. Its multiplier becomes a unit in $S_\Q$.

The distinction in $M_\C$ comes from the cup product. In the first cohomology of every
quotient curve there is exactly one copy of $H^1(E,\Q)$. The degree of the quotient's map to
$E$ is the value of a symmetric form on the generator of this multiplicity space. The
resulting lists of degrees are
\[
             (4,6,6,6,1,1)\qquad\text{and}\qquad (2,2,2,12,3,3).
\]
They define different Witt classes over $\Q_3$. A middle-cohomology construction extends this
calculation to an additive invariant on $M_\C/(4,\LL+1)$. In particular, the isomorphism of
Chow motives in Theorem~\ref{thm:main} is an isomorphism of additive motives. It does not
identify the middle cup pairings as forms with Hodge structure.

Sections~\ref{sec:group} and~\ref{sec:torus} establish the lattice isomorphism and the
annihilating polynomial. Section~\ref{sec:witt} constructs the invariant.
Sections~\ref{sec:curve} and~\ref{sec:frob} prove the multiplicity assertion by an explicit
calculation over $\F_5$. Section~\ref{sec:blow} proves Theorem~\ref{thm:main}, and
Section~\ref{sec:family} proves Theorem~\ref{thm:size}.

\section{Integral equivalence of two dihedral sets}\label{sec:group}

\subsection{Orbits and marks}

Write $D=\langle a,b\mid a^6=b^2=(ab)^2=1\rangle$. In $S_3\times C_2$ take $a$ to be a
three-cycle with nontrivial central coordinate and $b$ a transposition with trivial central
coordinate. Write $[H]$ in this section for the transitive set $D/H$, and use addition for
disjoint union. Webster's two sets are
\begin{equation}\label{eq:sets}
 \begin{aligned}
 U&=[\langle a^2\rangle]+[\langle b\rangle]+[\langle ab\rangle]
                 +[\langle a^3\rangle]+2[D],\\
 V&=[\langle a^2,b\rangle]+[\langle a^2,ab\rangle]+[\langle a\rangle]
                  +[1]+2[\langle b,a^3\rangle].
 \end{aligned}
\end{equation}
For a $D$-cover $C\to E$ and a finite $D$-set $T$, let $C_T$ be the disjoint union of $C/H$
over the orbits $D/H$ in $T$. We use $C_+=C_U$ and $C_-=C_V$.

For a subgroup $H$ denote the fixed point count by $m_H$. In the order
\[
\begin{gathered}
 1,\ \langle a^3\rangle,\ \langle a^2\rangle,\ \langle a\rangle,\
 \langle b\rangle,\ \langle ab\rangle,\\
 \langle b,a^3\rangle,\ \langle a^2,b\rangle,\ \langle a^2,ab\rangle,\ D
\end{gathered}
\]
the two rows of marks are
\[
 \begin{array}{c|rrrrrrrrrr}
 U&24&8&6&2&4&4&2&2&2&2\\
 V&24&8&6&2&4&4&2&2&2&0 .
 \end{array}
\]
Indeed $gK$ is fixed by $H$ precisely when $g^{-1}Hg\le K$. The list exhausts the conjugacy
classes of subgroups, since a subgroup outside the rotations is generated by its rotations and
one reflection. The mark homomorphism of the Burnside ring is injective by triangularity on
the transitive sets, ordered by stabilizer size. Thus $U$ and $V$ restrict to isomorphic sets
on every proper subgroup.

\subsection{From local matrices to an integral isomorphism}

\begin{prop}\label{prop:lattice}
There is a $D$-equivariant isomorphism $\Z[U]\simeq\Z[V]$.
\end{prop}
\begin{proof}
Put $A=\Z[U]$ and $B=\Z[V]$. We first give local matrices at the primes $2$ and $3$, then glue
their actions on rational multiplicity spaces. This last step is needed to pass from Webster's
equivalence over every field to an isomorphism over $\Z$.

Order the elements $a^i b^j$ of $D$ lexicographically by $(i,j)$, starting at $(0,0)$. Order
the six orbits as in \eqref{eq:sets}, repeating copies consecutively. Within each orbit order
left cosets by their least elements. Scan $U\times V$ lexicographically, with the
$V$-coordinate varying fastest. Assign the next digit of the indicated string whenever a new
diagonal orbit is encountered and keep that digit on the whole orbit.
\begin{center}
\small
\begin{tabular}{@{}cl@{}}
\toprule
$p$ & Entries on the $68$ orbits of $U\times V$\\
\midrule
$2$ & \texttt{01010110111101100001101111010000001010010101010011011101000101010111}\\
$3$ & \texttt{20201012200212021222011220122110220011200101121221122021200220102012}\\
\bottomrule
\end{tabular}
\end{center}
The matrix entry at row $y\in V$, column $x\in U$ is the digit at $(x,y)$. For clarity, the
orbit of $((i,gH),(j,g'K))$ is obtained by replacing $g,g'$ simultaneously by $hg,hg'$ for
each $h\in D$. The two integer determinants are $44\,625$ and $-14\,845\,706\,240$,
respectively. Each reduces to $1$ modulo its indicated prime. These integral matrices are
equivariant and yield isomorphisms $f_p:A_{\Z_p}\to B_{\Z_p}$.

Let \(T_i\) range through integral models of the six absolutely irreducible rational representations
\[
 1,\ s,\ u,\ su,\ v,\ w=uv,
\]
where \(s\) is the sign of \(S_3\), \(u\) the central character, \(v\) the standard plane of
\(S_3\). Use the coordinate sum-zero lattice for \(v\). For an integral lattice \(A\) put
\[
 A_i=\operatorname{Hom}_D(T_i,A),\qquad
 N_A=\bigoplus_i T_i\otimes A_i\ \subseteq A
\]
by evaluation. Evaluation is a rational isomorphism by split semisimplicity, hence integral
injectivity. In fact \(12A\subseteq N_A\). For \(x\in A\) and a basis \((e_j)\) of \(T_i\),
the maps
\(h_{ij}(v')=\sum_{g\in D} e_j^\vee(g^{-1}v')g x\)
are equivariant and
\(\sum_{i,j}(\dim T_i)h_{ij}(e_j)=12x\)
by the regular character. The same holds for \(B\). These Hom groups commute with flat base
change since they are kernels of finite systems of integral equations.

Choose integral bases of \(A_i,B_i\). Their ranks on both sides are \(6,2,2,2,4,2\). The
determinants of \(f_p\) on these multiplicity spaces are units, hence signs modulo 4 when
\(p=2\), and signs modulo 3 when \(p=3\). Negating one whole orbit summand on the source or
target changes the signs by its multiplicity vector modulo two. Among the summands of \(A,B\)
occur
\[
 1,\quad 1+s,\quad 1+u,\quad 1+su,\quad 1+v,\quad 1+u+v+w .
\]
The stabilizers in order are \(D,\langle a\rangle,\langle a^2,b\rangle,\langle
a^2,ab\rangle,\langle b,a^3\rangle,\langle b\rangle\). These decompositions follow by taking
invariants of each \(T_i\). The vectors span \(\mathbb F_2^6\). We can therefore adjust the
two local maps separately to make all six determinants one modulo 4 and modulo 3, respectively.

For each \(i\) choose a determinant-one integral matrix \(F_i:A_i\to B_i\) matching both
adjusted maps modulo 4 and 3. This uses the surjectivity of \({\rm SL}_m(\mathbb Z)\to{\rm
SL}_m(\mathbb Z/12)\). Over the two local factors a unimodular column has a unit pivot.
Elementary row operations reduce the matrix to a diagonal with determinant one, and paired
diagonal units \(\operatorname{diag}(r,r^{-1})\) are products of elementary matrices. The
Chinese remainder theorem lifts each operation on either factor with the identity on the other.

Together these matrices give \(F:N_A\to N_B\) and its rational extension. For \(x\in A\),
\(F(12x)\) agrees with \(f_2(12x)\) modulo \(4N_{B,\mathbb Z_2}\), hence belongs to
\(4B_{\mathbb Z_2}\). It belongs to \(3B_{\mathbb Z_3}\) in the same way. It already lies in
\(B\), so it belongs to \(12B\). Thus \(F(A)\subseteq B\). The inverse matrices satisfy the
same congruences with the inverse local maps, giving the reverse containment. This proves the
proposition.
\end{proof}

\section{An annihilator before localization}\label{sec:torus}

Let $C\to E$ be a geometrically connected $D$-cover of smooth projective curves. We require
the following condition at the branch points. All geometric inertia groups $I$ have order two.
When $I$ is central, the residue Galois image in $D/I$ is a proper subgroup.

\begin{prop}\label{prop:ann}
Under this condition the difference $x(C)=[C_U]-[C_V]$ satisfies
\begin{equation}\label{eq:P0}
 P_0(\LL)x(C)=0\quad\text{in }R_k,\qquad
 P_0(t)=t(t-1)^2(t^2-t+1)(t^2+t+1)^3 .
\end{equation}
In particular $x(C)$ maps to zero in $S_k$ and in $\MH_k$.
\end{prop}

We first describe the affine support calculation of \cite[\S\S3--4]{Ganz} for these sets. The
projective calculation below removes every factor $t+1$ from the multiplier. We will need this
refinement for the annihilator of $\LL-1$.

\subsection{Twisted coordinate tori}
On the \'etale locus \(E^\circ\), twisting by the torsor gives a map \(\rho\) from the
Burnside ring to the relative ring \(K_0(\mathrm{Var}_{E^\circ})\). It takes \(D/H\) to the
restriction of \(C/H\).

For a finite \(D\)-set \(T\), form \(Q_T(t)\) in the Burnside ring polynomial ring giving the
class of the twisted torus \(\mathbb G_m^T\) after applying \(\rho\) and setting \(t=\LL\). It
satisfies
\[
 m_J(Q_T(t))=\prod_{O\in J\backslash T}(t^{|O|}-1).
\]
To see this, start with \(Q_\varnothing=1\). From \(t^{|T|}\) subtract the classes of the
strata with proper support \(I\subsetneq T\), one per \(D\)-orbit of subsets, using the
polynomial for \(I\) under its setwise stabilizer and inducing to \(D\). Indeed the twisted
ambient affine space is a vector bundle, and over the finite \'etale cover for the stabilizer
each support stratum is the corresponding twisted torus. The mark counts the terms from
\(J\)-stable supports, which are exactly the unions of \(J\)-orbits. Expanding
\(\prod_O(1+(t^{|O|}-1))\) gives the formula by induction.

All proper marks of \(Q_V-Q_U\) vanish. For the full mark direct multiplication gives
\begin{equation}\label{eq:P}
 \begin{aligned}
 m_D(Q_V-Q_U)
   &=(t^2-1)^3(t^{12}-1)(t^3-1)^2\\
   &\quad -(t^4-1)(t^6-1)^3(t-1)^2=2P(t),\\
 P(t)&=t(t-1)^8(t+1)^4(t^2+1)(t^2-t+1)(t^2+t+1)^3 .
 \end{aligned}
\end{equation}
Since the full mark of $U-V$ is two, injectivity of marks gives $Q_V-Q_U=P(t)(U-V)$ in the
integral Burnside ring polynomial module. By Proposition~\ref{prop:lattice} the two tori are
equivariantly isomorphic by Laurent monomials. Consequently $P(\LL)\rho(U-V)=0$. Forgetting
the base is additive and linear for $\LL$.

\subsection{Branch contributions}

At a geometric point of $C$ over a branch point, let $I$ be the stabilizer. The reduced
geometric fiber of $C/H$ is the set of $H$-orbits on $D/I$, identified by inversion of double
cosets with the $I$-orbits on $D/H$. The residue Galois action on the fiber of $C$ commutes
with the deck action, so it factors through $N_D(I)/I$. The resulting action on the double
cosets is the induced action on the $I$-orbits, using inversion to pass between left and right
actions.

For a reflection $I$ its normalizer is proper. The restrictions of $U,V$ to the normalizer are
isomorphic by Section~\ref{sec:group}. For central $I$, the inverse image of the residue image
is proper by hypothesis, and we restrict to this subgroup instead. Thus in both cases the two
$I$-orbit sets are isomorphic as residue Galois sets. The reduced fibers have equal classes
over the residue field, hence also over $k$. In particular $P(\LL)x(C)=0$ in $R_k$.

\subsection{The quotient by orbit diagonals}
\begin{proof}[Proof of Proposition~\ref{prop:ann}]
Let \(J=\langle a^2\rangle\triangleleft D\), of order three. For a \(D\)-set \(T\), the fixed
sublattice \(\mathbb Z[T]^J\) is the diagonal copy of \(\mathbb Z[T/J]\) spanned by orbit
sums. Here \(T/J\) denotes the set of \(J\)-orbits. Regard these as cocharacter lattices. The
isomorphism in Proposition~\ref{prop:lattice} takes one fixed sublattice onto the other.
Consequently the quotient tori
\[
   \mathbb G_m^U/\mathbb G_m^{U/J}\quad\text{and}\quad
   \mathbb G_m^V/\mathbb G_m^{V/J}
\]
are \(D\)-equivariantly isomorphic.

For a surjection \(f:T\to B\) of finite \(D\)-sets, the torus modulo the diagonal copy of
\(\mathbb G_m^B\) is the open of
\(\prod_{b\in B}\mathbb P(\mathbb A^{f^{-1}(b)})\)
on which every coordinate is nonzero. As in the affine calculation, its twist has a class
polynomial \(R_f(t)\) with Burnside coefficients. For all \(H\le D\),
\begin{equation}\label{eq:marks}
 m_H(R_f(t))=
 \prod_{O\in H\backslash B}
 \frac{\displaystyle\prod_{\substack{O'\in H\backslash T\\f(O')=O}}
                        (t^{|O'|}-1)}{t^{|O|}-1}.
\end{equation}
These fractions are polynomials since \(|O|\) divides every size upstairs.

For the proof, first allow arbitrary projective coordinates. Over the finite \'etale cover
corresponding to \(B\) the coordinate spaces descend to a vector bundle of rank
\(r_b=|f^{-1}(b)|\), constant on each component. It is trivial on each rank piece after
passing to a Zariski open cover of the base. Indeed over a local base the finite algebra is
semilocal, and a finite projective module of constant rank over it is free, by lifting a basis
over its semisimple quotient and Nakayama's lemma. Bases spread to neighborhoods. After such
trivializations the twisted product of projective spaces is a product of Weil restrictions of
ordinary projective spaces along the finite \'etale rank pieces. Stratify by a cell index
\(0\le i_b<r_b\) on each factor. The twisted union of cells for an orbit of these labelings is
a vector bundle of rank \(\sum_b i_b\) over the finite \'etale cover for that orbit, since
permuting identical cells acts linearly. These calculations on the open cover combine by
stratifying the base. They give a Burnside polynomial for the full projective product with mark
\[
      \prod_{O\in H\backslash B}(1+t^{|O|}+\cdots+t^{(r_O-1)|O|}),
\]
where \(r_O\) is the common rank on \(O\).

Now subtract all proper supports \(I\subsetneq T\) meeting every fiber. Each contributes the
induced polynomial for \(I\to B\) under its setwise stabilizer. Taking marks counts precisely
the \(H\)-stable supports as in the affine case. Over each \(O\), summing the numerator of
\eqref{eq:marks} over nonempty subsets of the orbits upstairs gives \(t^{r_O|O|}-1\) by
product expansion. Dividing by \(t^{|O|}-1\) in the polynomial ring gives exactly the full
projective mark above. This proves \eqref{eq:marks} by induction on the size of \(T\).

The two bases $U/J$ and $V/J$ are isomorphic. Each consists of the regular orbit of
$D/J=C_2^2$, its three distinct two-element quotients and two fixed points. For the two orbit
maps, all proper marks of the difference of the polynomials in \eqref{eq:marks} still vanish.
Indeed the restrictions of the sets have matching orbit sizes both upstairs and downstairs,
and the product of the numerators only uses the upstairs orbits. By \eqref{eq:P} the full mark
of the difference for $V$ minus $U$ is
\[
               \frac{2P(t)}{(t^4-1)(t^2-1)^3(t-1)^2}=2P_0(t).
\]
Hence the difference is $P_0(t)(U-V)$. Twisting the isomorphic quotient tori, forgetting the
base and applying the same branch calculation proves \eqref{eq:P0}. Every division was
performed in a polynomial identity on marks. Finally $t^2+t+1$ divides $t^3-1$ and $t^2-t+1$
divides $t^6-1$, so all factors of $P_0(\LL)$ are units in $S_k$.
\end{proof}

\section{A Witt invariant of the middle cup product}\label{sec:witt}

\subsection{Cup products on multiplicity spaces}

Fix a complex elliptic curve \(E_0\) without complex multiplication, set \(T=H^1(E_0,\mathbb
Q)\), and write \(B_T\) for its cup product into \(\mathbb Q(-1)\). Then \(T\) is simple and
\(\operatorname{End}_{\rm HS}(T)=\mathbb Q\). For a smooth connected projective complex
\(n\)-fold \(X\) put \(w_{E_0}(X)=0\) for even \(n\). For odd \(n=2r+1\), consider
\[
  M_X=\operatorname{Hom}_{\rm HS}\big(T,H^n(X,\mathbb Q)(r)\big).
\]
The cup product $B_X$ on the target, composed with the trace map, is alternating with values
in \(\mathbb Q(-1)\). Define the rational form \(\lambda_X\) on \(M_X\) by
\[
   B_X(fv,gw)=\lambda_X(f,g) B_T(v,w).
\]
It exists since \(B_T\) identifies \(T\) with its twisted dual and the endomorphisms are
scalars. It is symmetric by alternation of the two pairings. It is nondegenerate since \(B_X\)
is perfect, and the \(T\)-isotypic part is orthogonal to the other summands in the semisimple
category of polarizable rational Hodge structures. Semisimplicity here follows by taking
orthogonal complements using any polarization, whose restriction to a Hodge substructure is
nondegenerate. The pairing defining \(\lambda_X\) is the cup product itself.

Take \(w_{E_0}(X)=[\lambda_X]\) in the Witt group \(W(\mathbb Q_3)\) after extending scalars
from \(\mathbb Q\). The Witt group identifies forms up to addition of hyperbolic planes. It is
killed by four. Indeed \(-2\) is a square in \(\mathbb Q_3\) by Hensel's lemma, so
\(\langle1,1\rangle\simeq\langle2,2\rangle\simeq\langle-1,-1\rangle\)
by the sum and difference basis and rescaling. Now diagonalize any form.

\begin{prop}\label{prop:witt}
This assignment on connected smooth projective varieties induces an additive map
\begin{equation}\label{eq:witt}
             w_{E_0}:M_{\C}/(4,\LL+1)\longrightarrow W(\Q_3).
\end{equation}
\end{prop}
\begin{proof}
We check the blowup relations of \cite[Theorem~3.1]{Bittner}. For a smooth center \(Z\subset
X\) of codimension \(c\), put \(A=\mathbb P(N_{Z/X})\), with projection \(p\), inclusion \(j\)
into the blowup and \(\xi=c_1(\mathcal O_A(1))\). The projective bundle formula writes the
middle cohomology of \(A\) in summands indexed \(i=0,\ldots,c-1\), coming from \(\xi^ip^*\).
Its pairing between summands \(i,h\) vanishes for \(i+h<c-1\), and for \(i+h=c-1\) it is the
base pairing, by integration on the fiber. For the blowup, in addition to the orthogonal
pullback of \(H^n(X)\), the middle summands are
\[
 j_*(\xi^{i-1}p^*H^{n-2i}(Z)),\quad 1\le i\le c-1
\]
with the appropriate Tate twists. These are the ordinary cohomological blowup decompositions,
obtained by comparing the relative sequences for \((X,Z)\) and \(({\rm Bl}_Z X,A)\). In detail
the relative groups are identified by collapsing the closed parts to points, and the
additional terms on \(A\) in positive \(\xi\)-degree lift by the displayed classes since
\(j^*j_*=-\xi\). Pullback on \(X\) is injective by degree one and any class left over after
matching restrictions is in the relative image. The same identity and fiber integration show
that the exceptional pairing vanishes for \(i+h<c\), and equals the negative base pairing for
\(i+h=c\). The pullback is orthogonal by the same fiber dimension bound.

For odd middle degree, after the common twist and \(\operatorname{Hom}_{\rm HS}(T,-)\), the
complementary indices still pair perfectly by duality. For either matrix the terms strictly
below half the complementary sum are isotropic. Their orthogonal complement is exactly their
sum with the central term if present, by the perfect pairings across that sum. Witt reduction
therefore leaves only the central term. The entries above the complementary sum do not affect
the reduction. For even middle degree the invariant is zero by definition. In all parities the
resulting formulas are
\[
 w(A)=\begin{cases}w(Z)&c\ {\rm odd},\\0&c\ {\rm even},\end{cases}
\qquad
 w({\rm Bl}_Z X)=w(X)-\begin{cases}0&c\ {\rm odd},\\w(Z)&c\ {\rm even}.\end{cases}
\]
They give Bittner's relation. With \(c=2\) in the projective bundle calculation,
\(w(X\times\mathbb P^1)=0\), hence \(w(\LL y)=-w(y)\) for every \(y\) by additivity. Since
multiplication by $\LL$ acts by $-1$, this extends to the localization by
$w(\LL^{-b}y)=(-1)^bw(y)$. Its target is killed by four, proving \eqref{eq:witt}.
\end{proof}

\subsection{Evaluation on the dihedral cover}

\begin{lemma}\label{lem:eval}
If $E=E_0$ and the pullback from $E$ accounts for the entire $T$-isotypic part of $H^1(C,\Q)$, then
\[
                  w_E(x(C))=\omega,\qquad
           \omega=[\qform{1,6,-2,-3}]\in W(\Q_3)
\]
has exact order two.
\end{lemma}
\begin{proof}
The same multiplicity-one assertion holds on every $C/H$ because pullback is injective and the
map to $E$ factors through the quotient. The generator given by pullback from $E$ has squared
length $[D:H]$ by the degree formula for cup products. In the Witt group we therefore obtain
\begin{align*}
 w_E(x(C))
    &= [\qform{4,6,6,6,1,1}]-[\qform{2,2,2,12,3,3}]\\
    &= 3[\qform{1,6,-2,-3}].
\end{align*}
Here $4$ and $12$ have the square classes of $1$ and $3$. The form
$\qform{1,-2}\otimes\qform{1,-3}$ is anisotropic over $\Q_3$. Indeed $a^2-2b^2$ has even
valuation for every nonzero pair by reduction modulo three after common scaling. It cannot
equal three times another nonzero value of this form. On the other hand two copies of
$\qform{1,-2}$ are hyperbolic since $\qform{1,1}\simeq\qform{2,2}$. Hence the tensor form
represents a nonzero class of order two and $3\omega=\omega$.
\end{proof}

We use $w_E$ only as an additive invariant with the indicated action of $\LL$. The passage
from rational Hodge structures to a finite-exponent Witt group is why the distinction in
Theorem~\ref{thm:main} is a statement about integral coefficients.

\section{A cover of genus 25}\label{sec:curve}

We use a family containing \eqref{eq:one}. Take $d$ to be an integer congruent to $1$ modulo
$5$, or a parameter transcendental over $\Q$. Over $\Q(d)$ let
\begin{equation}\label{eq:cover}
 E_d:\ z^2=x^3+x+d^2,\qquad Y^3+Y+z/d+1=0,\qquad W^2=x .
\end{equation}
Write $O$ for the origin at infinity. The cover $C_d\to E_d$ parametrizes an ordering of the
three cubic roots and a choice of $W$, with the natural $S_3\times C_2$ action. We use the
projective model described below. Write $x_d=x(C_d)$.

\begin{prop}\label{prop:geom}
The cover $C_d$ is smooth, projective and geometrically connected of genus $25$ with deck
group $D$. The branch conditions of Proposition~\ref{prop:ann} hold. Thus $P_0(\LL)x_d=0$ over
$\Q(d)$. Under any embedding into $\Q_5$ with $d\in1+5\Z_5$ the cover has good reduction with
the same special fiber as for $d=1$.
\end{prop}
\begin{proof}
View the last two polynomials of \eqref{eq:cover} as monic polynomials in the line bundle
$\OO(O)$, with coefficients in its successive tensor powers. The poles of $x,z$ at $O$ have
orders two and three. For transcendental $d$ an embedding into $\Q_5$ with the indicated
property exists because the ball $1+5\Z_5$ is uncountable.

The special fiber of the base is \(z^2=f(x)=x^3+x+1\). The discriminant
\(\Delta=-4-27(z+1)^2\) of the cubic has norm
\[
 (-4-27(1+f))^2-54^2f
 \equiv 4x^6+3x^4+x^3+4x^2+x+3\pmod5 .
\]
It is squarefree and nonzero at \(x=0\). The polynomial \(f\) is also squarefree with
\(f(0)\ne0\). Consequently the cubic discriminant has six distinct simple zeros disjoint from
the two simple zeros of \(x\). A multiple zero of the discriminant would give a multiple zero
of its norm, by the pushforward formula for divisors. At \(O\) the local coordinate \(x/z\)
gives leading coefficients one for both \(x\) and \(z\), of pole orders two and three. In this
frame of the line bundle the reduced equations at \(O\) are \(Y^3+1=0\) and \(W^2=1\), both
separable. All these smoothness and disjointness statements lift over \(\mathbb Z_5\),
including the absence of branching at \(O\).

The properness of the base ensures that a collision of branch sections in the generic fiber
would specialize to one in the special fiber.

The ordered roots give a finite flat degree-12 model. Indeed one can choose a root of the
monic cubic, then a root of the remaining monic quadratic, then \(W\). At a simple
discriminant zero the third cubic root is distinct and splits off \'etale locally. The
remaining equation has the form \(u^2=\text{unit}\cdot\Delta\), hence the total curve is
smooth over the base DVR there. The two simple zeros of \(x\) have the same local description.
Elsewhere the cover is \'etale. This gives a proper smooth model. In either geometric fiber
the cubic is irreducible over the base function field. Any rational root could have no poles
away from \(O\) and at worst a simple pole there by its monic equation. But the only such
functions are constants, which cannot solve \eqref{eq:cover}. A simple discriminant zero rules
out a square discriminant, giving \(S_3\). Its unique quadratic subfield has different branch
points from \(W^2=x\), hence the full group is \(S_3\times C_2=D\) and the cover is
geometrically connected. Riemann--Hurwitz gives \(2g(C_d)-2=8\cdot6=48\). Intermediate smooth
quotient curves have genus at most 25, again by Riemann--Hurwitz.

At the six cubic branch points the inertia is a reflection. At \(x=0\) it is central. There
\(z=\pm d\), so the cubic is \(Y^3+Y\) or \(Y^3+Y+2\). Respectively \(0,-1\) are rational
roots. Hence the residue Galois image on the cubic roots is proper in \(S_3\). This verifies
the branch condition. Proposition~\ref{prop:ann} gives the stated identity.
\end{proof}

The elliptic curve $E_1$ has $j$-invariant $6912/31$, so it has no complex multiplication. To
apply Lemma~\ref{lem:eval} we must rule out every additional copy of its first cohomology in
that of $C_1$. A single reduction suffices, provided we also rule out coincidences after
arbitrary finite extensions of the residue field.

\section{The elliptic multiplicity}\label{sec:frob}

\begin{prop}\label{prop:multi}
Let $d,e$ be parameters from one list of integers congruent to $1$ modulo $5$, or from one
algebraically independent set over $\Q$. They may coincide. After every embedding of $\Q(d,e)$
into $\C$, every Hodge map
\[
                 H^1(E_e,\Q)\longrightarrow H^1(C_d,\Q)
\]
has image in the pullback of $H^1(E_d,\Q)$.
\end{prop}

\subsection{The five nontrivial representations}

We first work on the common special fiber of Proposition~\ref{prop:geom}. For a fixed
auxiliary prime $\ell\ne5$ use rational $\ell$-adic cohomology over $\overline{\F}_5$. Write
$F$ for geometric Frobenius and use the convention $\det(t-F)$.
The \(D\)-invariant summand is pulled back from the reduced \(E_d\), which has nine rational
points and polynomial \(t^2+3t+5\). In general pullback from a quotient gives the subgroup
invariants with these rational coefficients. This follows from the degree and trace
identities, or by pushing forward the constant sheaf along the finite map and taking
invariants on each geometric fiber. Ramification is allowed.

The other five representations of Section~\ref{sec:group} have multiplicity spaces
\(\operatorname{Hom}_D(T_i,H^1(C_d))\), now taken over \(\mathbb Q_\ell\). Each has a perfect
alternating pairing up to the Tate twist from the symmetric invariant form on \(T_i\) and the
cup product. Thus Frobenius on a space of dimension \(2g\) is a symplectic similitude of
multiplier 5. If
\(t^{2g}+c_1t^{2g-1}+\cdots+c_{2g}\)
is its characteristic polynomial, \(c_{g+j}=5^jc_{g-j}\) with \(c_0=1\). This also follows by
expressing the five spaces as differences of the following curve cohomologies.

In order \(s,u,su\), use the three double covers with square roots of \(\Delta,x,\Delta x\),
subtracting the base. Their numbers of geometric branch points are \(6,2,8\), giving
\(g=3,1,4\) for the multiplicity spaces. For \(v\), take the degree-three curve of a single
root \(Y\) and subtract the base. Its permutation representation is \(1+v\) and it has six
simple ramifications, giving \(g=3\) for the difference. For \(w\) take the fiber product of
this degree-three cover with \(W^2=x\), subtract the two constituent covers and add the base.
The corresponding permutation representation before subtraction is \((1+v)(1+u)\). The fiber
product has genus 10 by the double cover of the genus-four single-root curve branched at six
points, so \(g=10-4-2+1=5\). Thus \(1+\sum_i g_i\dim T_i=25\) as required.

For each \(P\in E_1(\mathbb F_{5^n})\), let \(\sigma=\chi(\Delta(P)),\,\epsilon=\chi(x(P))\),
with the quadratic character extended by zero. Let \(\nu\) be the number of distinct rational
cubic roots at \(P\), minus one. Use the local equations above at \(O\). The five traces of
\(F^n\) are the negatives of the sums over \(P\) of
\[
 \sigma,\qquad\epsilon,\qquad\sigma\epsilon,\qquad\nu,\qquad\epsilon\nu.
\]
Indeed the double covers have \(1+\chi\) points per fiber, and the fiber product count is the
product of the two counts since the branch loci are disjoint. The sign follows from the curve
trace formula \cite[Tag 03V8]{Stacks}.

\subsection{Point counts and a finite certificate}

The trace sums just described give the following data.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & $\# E_1(\F_{5^n})$ & $s$ & $u$ & $su$ & $v$ & $w$\\
\midrule
1&9&1&1&1&$-5$&5\\
2&27&$-17$&$-9$&1&$-11$&$-11$\\
3&108&$-14$&$-14$&10&4&$-4$\\
4&675&$-37$&31&$-91$&53&$-39$\\
5&3069&101&101&$-39$&5&35\\
\bottomrule
\end{tabular}
\end{center}
For reproducibility, represent the fields in increasing order of $n$ by the quotients of
$\F_5[t]$ by
\[
         t,\quad t^2+2,\quad t^3+t+1,\quad t^4+2,\quad t^5+4t+3 .
\]
Irreducibility can be checked by trial division by monic polynomials through degree $\lfloor
n/2\rfloor$. In each field form the three frequency tables for $y^2$, $y^3$ and $y^3+y$ as $y$
runs through the field. Enumerate $x$ and take all square roots $z$ of $x^3+x+1$. For a finite
point use the frequency of $-z-1$ in the third table to count cubic roots. At infinity use the
frequency of $-1$ in the second table, with $\Delta=-27$ and the quadratic argument equal to
$1$. Subtracting one from the square frequency at each quadratic argument gives its character
value, including at zero.

For power sums $s_i$, Newton's recursion $jc_j=-\sum_{i=1}^j c_{j-i}s_i$ for $1\le j\le g$,
followed by the symmetry above, gives the coefficient rows below in descending degree. Each
row ends at its constant term.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
 & $c_0$ & $c_1$ & $c_2$ & $c_3$ & $c_4$ & $c_5$ & $c_6$ & $c_7$ & $c_8$ & $c_9$ & $c_{10}$\\
\midrule
$s$&1&$-1$&9&$-4$&45&$-25$&125\\
$u$&1&$-1$&5\\
$su$&1&$-1$&0&$-3$&26&$-15$&0&$-125$&625\\
$v$&1&5&18&47&90&125&125\\
$w$&1&$-5$&18&$-47$&113&$-248$&565&$-1175$&2250&$-3125$&3125\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{lem:gcd}
For each polynomial $A$ in the five rows, no root of $A$ is a root of $t^2+3t+5$ times a root
of unity.
\end{lemma}
\begin{proof}
Let $\alpha,\beta$ be the roots of $t^2+3t+5$. Then $R_A(t)=A(\alpha t)A(\beta t)$ belongs to
$\Z[t]$ and has degree at most $20$. If it had a root of unity of order $m$, then
$\varphi(m)\le20$. Each prime power dividing $m$ must have totient at most $20$. Consequently
$m$ divides
\[
     N=2^5\cdot3^3\cdot5^2\cdot7\cdot11\cdot13\cdot17\cdot19=6\,983\,776\,800.
\]
The five computations in $\F_{163}[t]$ give
\begin{equation}\label{eq:gcd}
              \gcd(R_A(t),t^N-1)=1.
\end{equation}
Here are explicit instructions to verify the small polynomial calculation. Put $b_0=2$,
$b_1=-3$, $b_i=-3b_{i-1}-5b_{i-2}$. If $A(t)=\sum_i a_i t^i$ in ascending order, use
\[
       R_A(t)=\sum_i5^i a_i^2 t^{2i}
                  +\sum_{i>j}5^j b_{i-j} a_i a_j t^{i+j}.
\]
Reduce the coefficients modulo $163$. Start with $U=1$, $V=t$ and $m=N$. While $m>0$, replace
$U$ by $UV\bmod R_A$ if $m$ is odd, then set $V=V^2\bmod R_A$ and $m=\lfloor m/2\rfloor$. The
monic Euclidean gcd of $R_A$ and $U-1$ gives \eqref{eq:gcd}. As a check, the resultants
$\operatorname{Res}(R_A,U-1)$ of these reduced polynomials in the order $s,u,su,v,w$ are
$69,119,144,152,146$ modulo $163$. A cyclotomic divisor over $\Q$ would be monic integral and
would remain a nonconstant common divisor after reduction.
\end{proof}

\subsection{Return to complex cohomology}

\begin{proof}[Proof of Proposition~\ref{prop:multi}]
Choose an embedding $\Q(d,e)\hookrightarrow\Q_5$ sending both parameters into $1+5\Z_5$. For
integer parameters this is automatic. For independent parameters choose the images
successively in the ball, avoiding the countable algebraic closures of the fields already
generated.

By Lemma~\ref{lem:gcd} and proper smooth base change, the Frobenius calculations apply to the
cohomology of the good lifts in \eqref{eq:cover}. In particular the nontrivial \(D\)-part of
\(H^1(C_d)\) and \(H^1(E_e)\) have disjoint Frobenius spectra after every finite extension of
\(\mathbb Q_5\). Such an extension replaces the eigenvalues by powers with the same positive
residue degree, and an equality would give one of the excluded ratios. Here one uses
\cite[Theorem~20.4 and its application over a discrete valuation ring]{Milne} with constant
\(\mathbb Z/\ell^r\) coefficients for \(\ell\ne5\), then passes to the rational \(\ell\)-adic
limit. The identification is equivariant for the unramified action and the deck group.

Suppose there were a rational Hodge morphism \(H^1(E_e)\to H^1(C_d)\) with non-invariant
image. After multiplying by a positive integer it is the pullback of a morphism \(h:C_d\to
E_e\). Indeed clear denominators to get a homomorphism of integral lattices. Its dual on
homology respects complex structures by Hodge compatibility, so defines a map of the Jacobian
to \(E_e\), which is algebraic by projectivity. Compose with the Abel map of the curve. For
some \(g\in D\) the map \(h-h\circ g\) is nonconstant. This condition, including two geometric
points with distinct values of that difference, can be spread over a finitely generated
algebra over \(\mathbb Q(d,e)\). Shrink to retain the displayed inequality and specialize at a
closed point. This works because all schemes and maps are of finite presentation, the
inequality is open, and the points can be included among the data. It gives such an \(h\) over
a finite extension of the parameter field. Via the chosen 5-adic embedding this gives the maps
over a finite extension of \(\mathbb Q_5\).

On \(\ell\)-adic \(H^1\), the resulting map
\((1-g^*)h^*\)
is injective by the degree of the nonconstant difference morphism. The formula follows from
additivity of degree-one cohomology under the elliptic group law, by K\"unneth and restriction
to the two axes. Its image is in the nontrivial \(D\)-part, contradicting the disjoint
Frobenius spectra. This proves the assertion for the original complex embedding.
\end{proof}

\section{Integral Chow motives and rational threefolds}\label{sec:blow}

\subsection{Correspondences from permutation matrices}

Return to the cover \eqref{eq:one} over $\Q$. For the next lemma the ground field may be any
field of characteristic zero. Write $h(-)$ for the Chow motive with integral coefficients.

\begin{lemma}\label{lem:mot}
For a $D$-cover of smooth projective curves $C\to E$, an isomorphism $\Z[T]\simeq\Z[T']$ of
permutation lattices gives an isomorphism $h(C_T)\simeq h(C_{T'})$.
\end{lemma}
\begin{proof}
Over the \'etale locus of $E$, an equivariant integer matrix gives a cycle on the relative
product by putting its entries on pairs of sheets. This is defined over the ground field since
the coefficients are constant on diagonal orbits. Take the closure of each component with its
coefficient in $C_T\times_E C_{T'}$ and regard the resulting cycle as a correspondence in the
ordinary product. Every component has dimension one.

We check composition before passing to rational equivalence. For two consecutive matrices, the
intersection of the pulled-back correspondences in the triple product is supported in the
triple fiber product over $E$. It is finite over $E$, so it has dimension at most one. The
expected dimension is one, hence the cycles intersect properly. On the \'etale locus the
composition is matrix multiplication, as is seen after splitting the sheets. No
one-dimensional component lies over a branch point. Therefore the intersection and pushforward
give exactly the closure of the matrix product. In particular the identity matrix gives the
diagonal. Applying this construction to the lattice isomorphism and its inverse proves the
assertion over $\Z$.
\end{proof}

\subsection{Survival under extension of fields}

\begin{lemma}\label{lem:descent}
Let $k$ have characteristic zero and $k_0\subset k$ be finitely generated over $\Q$. Suppose
$y\in M_{k_0}$ maps into $(4,\LL+1)M_k$. Then there is a finitely generated field $k_0\subset
k'\subset k$ over $\Q$ such that $y$ maps into $(4,\LL+1)M_{k'}$.
\end{lemma}
\begin{proof}
Write $y=4a+(\LL+1)b$ over $k$. Clearing denominators and multiplying by a further power of
$\LL$ gives one equality in $R_k$. Its proof in the scissor presentation is a finite sum of
relations and isomorphisms. The varieties, closed subvarieties, open complements, isomorphisms
and inverses all descend to a field generated by finitely many coefficients over $k_0$. The
same equality after localization proves the claim.
\end{proof}

By Proposition~\ref{prop:multi}, all copies of $H^1(E_1,\Q)$ in the first cohomology of $C_1$
lie in the invariant part, which is the pullback from $E_1$. Thus Lemma~\ref{lem:eval} gives
$w_{E_1}(x_1)=\omega\ne0$. If $x_1$ were in $(4,\LL+1)M_k$, apply Lemma~\ref{lem:descent} with
$k_0=\Q$ and embed the resulting field $k'$ in $\C$. This would contradict \eqref{eq:witt}. In
particular the argument applies when $k$ itself has no embedding into $\C$.

\subsection{The two blowups}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Embed $C_+$ and $C_-$ as disjoint unions of smooth curves in two copies of $\PP^3_\Q$. For
existence, take a very ample embedding of each curve and project generally to three-space. The
closure of the secants and tangent lines has dimension at most three, so a general projection
center avoids it. Translate the individual images by general projective transformations to
make them disjoint, using $1+1<3$. The allowed choices form nonempty opens in rational
parameter spaces over the infinite field $\Q$.

Form $Y_\pm=\Bl_{C_\pm}\PP^3$. These varieties are smooth, projective and rational over $\Q$.
Each of the six geometrically connected components of the center contributes a single
exceptional divisor class to the Picard group. In particular the geometric Picard number is
$1+6=7$. The blowup formulas in the Grothendieck ring and in integral Chow motives give
\begin{equation}\label{eq:blow}
 \begin{aligned}
    {[Y_\pm]}&=[\PP^3]+\LL[C_\pm],\\
    h(Y_\pm)&\simeq h(\PP^3)\oplus\big(h(C_\pm)\otimes\mathbb L_{\rm mot}\big),
 \end{aligned}
\end{equation}
where $\mathbb L_{\rm mot}$ is the Lefschetz motive. For the second formula apply the integral
projective bundle and blowup formulas \cite[\S\S3.3 and 6.7]{Fulton} after product with any
smooth projective test variety. The pullback and the exceptional correspondence give the
resulting direct sum on Chow groups in every degree. The identity principle for
correspondences yields the stated motive isomorphism.

Proposition~\ref{prop:lattice} and Lemma~\ref{lem:mot} identify the two center motives, and
hence the two motives in \eqref{eq:blow}. Meanwhile $\delta_k=\LL x_1$ after scalar extension.
Proposition~\ref{prop:geom} gives $P_0(\LL)\delta_k=0$, so $\delta_k$ vanishes in $S_k$ and
$\MH_k$. Since $\LL$ is a unit in $M_k$ and $x_1$ is nonzero modulo $(4,\LL+1)$ over every
such $k$, we obtain \eqref{eq:main}.
\end{proof}

The two middle Hodge structures over $\C$ are isomorphic as rational Hodge structures. An
isometry for the middle cup products would also identify their forms on the $H^1(E_1,\Q)$
multiplicity spaces. The Witt difference on these spaces is $-\omega$ by \eqref{eq:blow} and
Proposition~\ref{prop:witt}, which rules out such an isometry.

\section{The size of the kernel and the annihilator}\label{sec:family}

\subsection{Independent tests on the family}

Choose \(|k|\) parameters \(d\) so the complex elliptic curves are pairwise nonisogenous
without complex multiplication after any embedding of a finite parameter field into \(\mathbb
C\). For uncountable \(k\), take a transcendence basis, of cardinality \(|k|\). The
\(j\)-invariants \(6912/(4+27d^4)\) are algebraically independent. For countable \(k\) take
integer parameters \(d\equiv1\bmod5\), starting with 1. For the next parameter require
divisibility by all primes \(>3\) already found dividing the previous denominators
\(4+27d_i^4\). These primes do not include 5. The Chinese remainder theorem gives such a
\(d\). The new denominator is prime to 3, has 2-adic valuation at most two, and is at least
31. It has a new prime divisor \(>3\), and its \(j\)-invariant has negative valuation there.
Previous ones are integral there. Thus these curves are pairwise nonisogenous. Indeed
isogenies factor into prime-degree isogenies over \(\mathbb C\), and the modular polynomial is
monic integral in either variable, preserving integrality at every valuation. The same
polynomials preclude isogenies between independent transcendental invariants. CM
\(j\)-invariants are algebraic integers. For these standard facts see \cite[Lectures~19 and
20]{Suth}.

By Proposition~\ref{prop:multi}, every copy of $H^1(E_e,\Q)$ in $H^1(C_d,\Q)$ lies in the
summand pulled back from $E_d$. This summand is simple and has endomorphism algebra $\Q$.
Consequently the multiplicity is one when $e=d$ and zero otherwise. This remains true on the
quotients used in \eqref{eq:sets}. Lemma~\ref{lem:eval} gives, in every complex realization of
a finite list,
\begin{equation}\label{eq:read}
                     w_{E_e}(x_d)=
                      \begin{cases}
                        \omega&e=d,\\
                        0&e\ne d.
                      \end{cases}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:size}]
Suppose a finite sum $\sum n_d x_d$ belongs to $(4,\LL+1)M_k$. Lemma~\ref{lem:descent} applies
with the field generated by the parameters involved. Embed the descended field in $\C$ and
apply \eqref{eq:read} for each parameter in turn. Each integer $n_d$ is even. Thus the $x_d$
are distinct and nonzero even in $M_k/(4,\LL+1)$, and in particular in $M_k/4M_k$. They all
vanish in $S_k$ by Proposition~\ref{prop:geom}. Since $k$ is infinite and varieties are of
finite presentation, $|M_k|\le |k|$. This proves the kernel assertions for \eqref{eq:maps} and
for their reductions modulo four.

\paragraph{The factor $\LL-1$.}
In $R_k$ put
\[
        y_d=\LL(\LL^2-\LL+1)(\LL^2+\LL+1)^3 x_d .
\]
Equation~\eqref{eq:P0} gives $(\LL-1)^2y_d=0$ before localization. The scalar multiplying
$x_d$ evaluates to $-3$ at $-1$, so the readings in \eqref{eq:read} are unchanged because
$2\omega=0$. The same descent argument distinguishes all the $y_d$ in each of
\[
                     R_k,\quad M_k,\quad R_k/4R_k,\quad M_k/4M_k .
\]
In any one of these rings let $B$ be the additive subgroup generated by the $y_d$ and
$(\LL-1)y_d$. Then $|B|=|k|$ and the endomorphism $f$ of $B$ given by multiplication by
$\LL-1$ has square zero. Thus $\operatorname{im} f\subseteq\ker f$ and
\[
           |k|=|B|=|\ker f|\,|\operatorname{im}f|\le|\ker f|^2.
\]
Since $|k|$ is infinite, $|\ker f|=|k|$. Finally $\LL-1$ is itself nonzero even in $M_k/4M_k$.
Otherwise a finite presentation of the alleged divisibility by four would spread to $\C$ as in
Lemma~\ref{lem:descent}. The Hodge--Deligne polynomial there sends it to $uv-1$, nonzero
modulo four in $\Z[u,v,(uv)^{-1}]$. This proves all the annihilator assertions.
\end{proof}

\paragraph{Coefficient scope.}
The class $\omega$ has order two in $W(\Q_3)$. This gives a test for nonvanishing of $x_d$
without determining its additive order in $M_k$. In particular the argument leaves open
injectivity after tensoring both sides of the completion map with $\Q$. It also leaves open
injectivity of $S_k\to\MH_k$, since the examples already vanish in $S_k$.

\end{document}